\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={No unconditional vacuum entanglement from four kicks with a common local interval},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{No unconditional vacuum entanglement from four kicks with a common local interval}
\ifdefined\AnonymousReview
  \author{Anonymous}
  \hypersetup{pdfauthor={}}
\else
  \author{Lin Tao\\[2pt]\small Independent Researcher, Shanghai, China\\
    \small\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\enspace
    \href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
  \hypersetup{pdfauthor={Lin Tao}}
\fi
\date{19 December 2026}

\allowdisplaybreaks[2]
\begin{document}
\maketitle
\begin{abstract}
Can shifting one laboratory's clock enable vacuum-entanglement extraction in a four-kick protocol? We consider two static laboratories in the $3+1$-dimensional massless scalar vacuum. Both use translated copies of one smooth nonnegative radial spatial profile and two instantaneous local couplings separated by the same local interval. The clock offset, coupling strengths and Hermitian generators on finite-dimensional probes are arbitrary, subject to strict spacelike separation of the complete cross-laboratory supports. We prove that all unconditional outputs from initially product probes are separable. Swapping the two coordinates of one site's cross block gives a positive matrix bounded by a reflected synchronous block. A uniform noise inequality with a rational certificate yields an explicit shared-displacement Gaussian product model preserving all ordered Weyl expectations. The result does not address unequal local intervals, different profiles, extra kicks, or postselection.
\end{abstract}
\section{Setting and main result}\label{setting-and-main-result}

Let two static laboratories be separated by distance \(D\) and each
interact with the massless real scalar vacuum via two instantaneous Weyl
couplings. The two pulse times are \((0,\Delta)\) and
\((\delta,\delta+\Delta)\); \(\Delta>0\) is common, and \(\delta\) is
arbitrary. The spatial smearings are identical translations of a real
nonzero nonnegative smooth radial profile of outer support radius \(R>0\).
All four cross-laboratory pairs have strictly spacelike supports: we
assume \(D>2R+\Delta+|\delta|\). The outer sphere belongs to the
support by radial symmetry and closure. The two outer spheres intersect
if \(D\le 2R\); otherwise they realize the nearest spatial distance
\(D-2R\). The largest absolute time lag is \(\Delta+|\delta|\), so
the inequality is equivalent to strict cross-laboratory spacelike separation.

\noindent\textbf{Theorem.} Under these assumptions, the unconditional output
from any product state of two finite-dimensional probes, initially
independent of the vacuum, is separable for every choice of finite
coupling strengths and local Hermitian generators.

The proof below covers the nonzero local commutator case. If it
vanishes, all four accessed field observables commute: their joint
spectral law directly expresses the probe state as a mixture of locally
evolved product probes. No field separability outside this
four-observable restriction is asserted.

\subsection{Physical blocks}\label{physical-blocks}

Set \(c=\hbar=1,\ t=\Delta/R,\ u=\delta/R,\ D_*=D/R,\ d=D_*-|u|>2+t\).
Absorb the profile mass into the strengths and multiply each unit-mass
smeared field by \(2\pi R\). In radius-one coordinates write
\(d\mu=4\pi r^2 f(r)dr\) for the radial probability law. Write
\(F(z)=\int_0^1\mathrm{sinc}(rz)d\mu(r)\) with radial probability
measure \(\mu\) and sinc equal to sine divided by its argument. The
local ordered Gram matrix W and the auxiliary real matrix P are \[
 W=\begin{pmatrix}M&C+iS\\ C-iS&M\end{pmatrix},\quad
 (M,C,S)=\int_0^\infty kF(k)^2(1,\cos kt,\sin kt)dk,
\quad P_d=\begin{pmatrix}b&a\\a&b\end{pmatrix},
\] \[
 (a,b)=d^{-1}\int_0^\infty e^{-dx}F(ix)^2(1,\cosh tx)dx.
\] Write \(\mathrm{sinc}(0)=1\). With the early observable first,
the local commutator is \(2iS\), where \(S=2\pi^2 t(f*f)(t)\).
Thus \(S>0\) in the noncommuting case. Indeed
angular integration of \(d^3k/[2k(2\pi)^3]\) gives W, the formula for S
follows by radial Fourier inversion, and the support of the convolution
forces \(0<t<2\). For a cross lag v the same angular integration
supplies \[
 K(v)=D_*^{-1}\int_0^\infty\sin(D_*k)\cos(vk)F(k)^2dk
 =D_*^{-1}\int_0^\infty e^{-D_*x}\cosh(vx)F(ix)^2dx .
\] The imaginary part vanishes by microcausality. Rotate each
exponential with frequency \(D_*\pm v>2\) through the first quadrant and
take its imaginary part. Smooth compact support gives arbitrary inverse
powers times \(e^{2\operatorname{Im}k}\) for the squared transform by
integration by parts. Radial reality makes \(F(ix)\) real.

\section{The offset comparison}\label{the-offset-comparison}

In chronological coordinates the cross block is \[
 B_u=\begin{pmatrix}K(u)&K(u+t)\\K(u-t)&K(u)\end{pmatrix}.
\] Let J exchange two coordinates. Set \(H=B_u J\),
\(v_\pm=(e^{\pm tx/2},e^{\mp tx/2})^T\). Then \[
 H=\int_0^\infty \frac{F(ix)^2}{2D_*}
 \sum_{\sigma=\pm1}e^{-(D_*-\sigma u)x}v_\sigma v_\sigma^T dx,
 \qquad 0\preceq H\preceq(d/D_*)P_d\preceq P_d.
\] Each rank-one summand is positive semidefinite, and both exponential
rates are at least \(d\). Replacing both rates by \(d\) gives
\((d/D_*)P_d\) as a bound in positive-semidefinite order.

The noise lemma proved below gives \(W-P_d\succ(t^2/100)I\). Thus
\(W-H\) and \(W-JHJ=J\overline{(W-H)}J\) satisfy the same lower bound.
The transposed uncertainty test also follows directly. In the physical
chronological order use
\(V=\operatorname{Re}\left(\begin{smallmatrix} W&B_u\\B_u^T&W\end{smallmatrix}\right)\)
and \(\Omega_0=2\operatorname{Im}W\). Reversing the second symplectic
sign in \(V+i(\Omega_0\oplus\Omega_0)/2\) and then permuting by
\(I\oplus J\) gives diagonal blocks W and cross blocks H, hence the two
tests \(W\pm H\succeq0\). The permutation is only algebraic.

\section{Exact transfer to the
probes}\label{exact-transfer-to-the-probes}

For clarity, construct the separable state on the accessed Weyl algebras
explicitly. Use independent Gaussian modes of real covariances
\(\operatorname{Re}W-H,\operatorname{Re}W-JHJ\) with the
\textbf{original} local commutator \(2iS\) for each ordered pair. The
previous inequalities give the uncertainty condition, with canonical
normalization by dividing both coordinates by \(\sqrt{2S}\).
After this normalization each real covariance has determinant at least
\(1/4\) and is positive definite, so a symplectic change of coordinates
takes it to a thermal one-mode covariance. Add a
classical Gaussian displacement \((z,Jz)\) with \(\mathbb E zz^T=H\) and
zero mean. Its cross block is \(HJ=B_u\), and both full local
covariances are restored. This mixture of product states reproduces the
vacuum on all four accessed observables in the Weyl sense.

Specifically, writing \(\Omega=\Omega_0\oplus\Omega_0\), every ordered
word has expectation \[
 \left\langle\prod_j e^{i h_j^T X}\right\rangle
 =\exp\left[-\frac{i}{2}\sum_{j<k}h_j^T\Omega h_k
 -\frac{1}{2}(\sum_j h_j)^T V(\sum_j h_j)\right].
\] Spectrally expanding each local detector generator in the kick
\(e^{-i\lambda A\otimes X_j}\) gives precisely such words on the two
branches of the density matrix. Cross-site factors commute. Within a
site the ordering phase above is unchanged. Conditional on z each
station therefore runs its own local channel on its own input, and
averaging gives a convex mixture of product detector states. The detector negativity is therefore zero.

\section{Synchronous criterion and comparison with prior work}

For \(u=0\), \(B_0=\bigl(\begin{smallmatrix}a&b\\b&a\end{smallmatrix}\bigr)\)
and \(B_0J=P_d=|B_0|\). The sign condition gives an exact criterion
in the synchronous two-qubit setting: \(W-P_d\succeq0\) rules out
entanglement for every choice of strengths and axes by the Gaussian
construction above.
If \(W-P_d\) has a negative eigenvalue, its equal diagonals
allow a normalized negative eigenvector z with \(z_2=\bar z_1\) (choose
such a vector also in the scalar case). Use transverse axes with
ground-to-excited matrix elements \(z_j/|z_j|\) and strengths
\(\epsilon |z_j|\) on both sides. The single-excitation block after
partial transpose has diagonal entries \(\epsilon^2 z^\dagger Wz\) and
off-diagonal modulus \(\epsilon^2|z^TB_0z|\) to leading order. This
follows from the first-order amplitude \(-i\epsilon\sum z_jX_j\) per
side and its two-site product for double excitation. Swapping the
components conjugates z, so \(z^TB_0z=z^\dagger P_d z\). The smaller block
eigenvalue is negative for sufficiently small positive \(\epsilon\), since the
finite Weyl sums are analytic with even remainder of order four. This is
an unconditional witness by a principal submatrix. Appendix A bounds \(W-P_d\) from below throughout the stated domain.

Single impulsive couplings were ruled out for coherent scalar field
states, including the vacuum, by \cite[Theorem~3]{one}.
The general three-coupling argument in \cite[Sec.~III and Fig.~2]{two}
leaves four couplings as the minimum count when all cross-laboratory
interactions commute. Its four-coupling examples allow choices outside
the identical radial profiles and common local interval used here.
The phase-space transposition is the one-mode-per-site Gaussian
test of \cite[Eq.~(19)]{simon}. The channel conclusion here follows
directly by matching Weyl words with a separable Gaussian mixture.
Pulse trains approaching continuous switching \cite[Fig.~6]{train}
and multimode field--momentum sampling \cite[pp.~13--15]{multi}
use larger families of field observables than the four used here.

\appendix

\section{Uniform noise lemma}\label{uniform-noise-lemma}

The smaller eigenvalue of \(W-P_d\) is the minimum over
\(0\le\theta\le\pi\) of \[
 L-X,\qquad L=\int_0^\infty kF(k)^2[1-\cos(kt-\theta)]dk,\qquad X=b-a\cos\theta .
\] Here \(\theta\) is a Rayleigh quotient phase. It introduces no
detector or field freedom.

\subsection{The joint tail estimate}\label{the-joint-tail-estimate}

For every x positive we prove \[
 e^{-2x} F(ix)^2 e^{-tx}(\cosh tx-\cos\theta)\le \frac{4L}{\pi x^2}. \tag{1}
\] Let P denote averaging with density \(p(k)=x/[\pi(x^2+k^2)]\) on the
whole real axis. The function \(e^{iz}F(z)\) is bounded analytic in the
upper half-plane because sinc is the characteristic function of a
uniform projection supported in {[}-r,r{]}. Thus
\(\log(e^{-2x}F(ix)^2)\le P\log F^2\). Indeed map the disk center to ix,
apply the circular log mean inequality at radii increasing to one and
use Fatou on the negative log of the bounded modulus. With
\(w=|k|(1-\cos(t|k|-\theta))\), Jensen gives \[
 P\log(F^2w/p)\le\log(2L),\quad
 P\log p=-\log(4\pi x),\quad P\log|k|=\log x .
\] The last two follow by \(k=x\tan v\) and the elementary log-cosine
integral.

For the unfolded factor,
\(P\log(1-\cos(tk-\theta))=\log[e^{-tx}(\cosh tx-\cos\theta)]\). Expand
\(\log(|1-\rho e^{i(tk-\theta)}|^2/2)\) for \(\rho\) below one, average
each harmonic using \(P e^{inkt}=e^{-|n|tx}\), then take \(\rho\) up to
one. Periodizing the density gives bounded weights and the logarithmic
singularity is integrable (for \(\rho\) above one half use
\(|1-\rho e^{iu}|^2\ge1-\cos u\)).

Folding subtracts from this mean \[
 \frac{2}{\pi}\int_0^\infty \frac{y}{y^2+u^2}
 \log\left|\frac{\sin((u+\theta)/2)}{\sin((u-\theta)/2)}\right|du,\quad y=tx .
\] The log ratio is nonnegative on (0,\(\pi\)), periodic and odd. Each
negative half-period beyond \(\pi\) dominates the following positive one
by reflection about their common endpoint and decreasing weight. On
(0,\(\pi\)) the log is bounded above by \(\log((u+\theta)/|u-\theta|)\)
by monotonicity of sinc. Extend this positive bound to infinity. For
\(\theta\) positive, changing to log u makes the two factors translates
of the even decreasing functions \(1/(2\cosh v)\) and
\(\log\coth(|v|/2)\). Their product integral is maximal at coincident
centers by intersecting interval superlevel sets. At y=\(\theta\) the
integral before the prefactor equals \[
 2\int_0^1\frac{\log((1+s)/(1-s))}{1+s^2}ds
 =2\int_0^1\frac{-\log s}{1+s^2}ds<2
\] by inversion and then the fractional linear substitution. The loss is
below \(4/\pi<\log4\), also valid at \(\theta\) zero. Combining these
log bounds proves (1).

Since \(d>2+t\), (1) bounds the part of X above x=6 by
\(4L/(6\pi d)<0.11L\). This is where the very same real-axis noise pays
for the imaginary-axis tail, even as clearance tends to zero.

\subsection{Low imaginary frequencies and large
phase}\label{low-imaginary-frequencies-and-large-phase}

Set \(q=\theta/t\). For \(0\le l\le t\), the part below 6 satisfies \[
 X_{\rm low}/t^2\le A(l)q^2/2+E(l),\qquad
 A(l)=\frac{H(4+l)+H(l)-2H(2+l)}{4(2+l)},\quad H(u)=u\log u,\ H(0)=0 .
\] Indeed \(F(ix)\le\sinh(x)/x\). The coefficient of \(1-\cos\theta\) is
bounded by integrating this shell square against \(e^{-(2+l)x}/(2+l)\)
to infinity, giving A by integration by parts. For the other term use \[
 E(l)\ge \frac{1}{8(2+l)}\int_0^6(1-e^{-2x})^2
 \left(\frac{1-e^{-tx}}{tx}\right)^2 dx .
\] A valid choice is \(6/[8(2+l)(1+3l)]\) since
\((1-e^{-v})/v\le1/(1+v/2)\) by differentiation. At l=0 retain the first
square, whose integral is below 5.26, and take 5.26/16.

For \(q\ge9/2\), on k in {[}0,2{]} concavity of sine gives \[
 L/(1-\cos\theta)\ge\int_0^2 k(1-k^2/6)^2(1-2k/9)^2dk=4814/8505 .
\] Indeed \(F(k)\ge \mathrm{sinc}(k)\ge1-k^2/6\) on this band, and
\(\sin((\theta-kt)/2)/\sin(\theta/2)\ge 1-k/q\) by concavity.
Keeping the exact phase factor in the \(A\) term gives \[
 (L-X)/(1-\cos\theta)\ge .89(4814/8505)-\log(2)/2-(5.26/16)\pi^2/[2(9/2)^2]>.07 .
\] Since \(1-\cos\theta\ge2q^2t^2/\pi^2\), this suffices.

\subsection{Finite dual certificate for all remaining
phases}\label{finite-dual-certificate-for-all-remaining-phases}

Cover \(0<t<2,\ 0\le q\le 9/2\) by closed intervals of width 1/20
starting at m/20 and n/20 respectively. Only boxes with \(mn\le1257\)
need checking since mn \(\le\) 400\(\theta\) \(\le\) 400\(\pi\). No use
of a sampled minimum is made. For each frequency cell {[}i/N,(i+1)/N{]}
below 32 take a lower bound W\textsubscript{i}/Z on the integrated
weight in L divided by \(t^2\). The integrand weight is \[
 k(k-q)^2\mathrm{sinc}^2((k-q)t/2)/2 .
\] Use the left endpoint for k, the smallest distance for the square,
and the largest distance and time for sinc, replacing it by zero from
argument 3.14 onward. The code variables lo, hi are distances in
hundredths. These bounds hold pointwise after multiplying by N. Let
G\textsubscript{i} be the uniform cell average of F. Dropping higher
frequencies and applying Jensen gives \[
 L/t^2\ge Z^{-1}\sum_i W_iG_i^2\ge Z^{-1}(2\sum_iY_iG_i-\sum_{W_i>0}Y_i^2/W_i).
\] Any integer vector Y vanishing at zero weights works. The floating
solver only proposes Y. For every \(\mu\), the linear term is bounded
below by the minimum over radii of the summed cell averages of sinc
weighted by Y. V/B tabulates midpoint sinc at radius nodes spaced by 1/R
(R here is the integer mesh count). Because
\(\mathrm{sinc}(z)=\int_0^1\cos(uz)du\), the second derivative has
magnitude at most 1/3. Midpoint integration and linear interpolation
thus cost at most \[
 1/(72N^2)+(i+1)^2/(24N^2R^2)+2/B
\] per unit absolute coefficient, including table rounding. The code
subtracts this error and rounds costs upward. The dot product has a
checked absolute sum limit and all other large certificate products use
Python integers.

The table rotates by 1/D. The truncated cosine and sine, including
integer divisions, differ from their targets by less than 4/P each by
the alternating remainder. Including the next multiplication floors, the
complex error after j steps is below 10j/P for j up to KD by induction
using the rotation norm at most 1+6/P. Dividing by j/D and flooring
therefore costs less than 2/B. For H the reduced arguments lie in
\([1,6]\), so the log series error before recursive rescaling is at most
\(12(5/7)^{121}/[121(1-25/49)]<10^{-18}\). The added allowance covers
the geometric recursion and the linear combination.

\subsection{Reproduction}\label{reproduction}

The supplement `check\_offset.py` requires NumPy and SciPy. Run with
assertions enabled. The certificate covers 2,620 closed boxes in 40 strips. The
smallest reported strip bound is approximately \(0.02391038698\).
The proof uses the exact rational comparison to \(1/100\).
Floating-point optimization proposes candidate integer vectors.
The verification uses their integer entries and rational bounds.

\section*{Declarations}
\textbf{Funding.} This research received no external funding.

\textbf{Data availability.} No empirical data were used. The supplementary
archive contains the verification code and reproduction instructions.

\textbf{AI assistance.} The author directed the research through conversations with an AI assistant. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author checked and understood some, but not all, parts of the work.

\section*{Conflicts of Interest}
The author declares no conflicts of interest.

\end{document}